\documentclass[11pt]{amsart}
\usepackage[a4paper,margin=2.8cm]{geometry}
\usepackage{amssymb,booktabs,tikz}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\title{A simple 22-sided polygon with two mutually invisible interior points}
\author{Vamshi Jandhyala}
\date{14 December 2026}

\begin{document}

\begin{abstract}
We give a simple polygon with 22 sides, all of them on the unit grid, containing two interior points that no
light ray joins when the walls are mirrors and light reaching a corner is absorbed. This answers the question of
de Winter and Tokarsky, going back to Tokarsky in 1995, whether a simple polygon with fewer than 24 sides can have
such points; to our knowledge 24 was the least number of sides previously published. The room consists of three
reflected copies of a five-square tile, and invisibility is proved by a colouring of its 15 unit squares that every
light path must respect. Light passes through four corners of the tile, and the colouring follows it there.
\end{abstract}

\maketitle

\section{The question}

Picture a room whose walls are mirrors and a candle at a point $P$ of the floor. Light leaves $P$ in every
direction and reflects off the walls by the usual law; a ray that reaches a corner of the room stops there,
since reflection at a corner is undefined. Must every other point of the room be lit?

For rooms with curved walls the answer has been no since Penrose and Penrose~\cite{PP}. For polygonal rooms the
question is attributed to Ernst Straus in the early 1950s~\cite{Tok}; Klee~\cite{Klee} asked in print whether every
polygonal room can at least be lit from some point. Tokarsky~\cite{Tok} answered the question of illumination from every point in the negative
with a 26-sided polygon containing two interior points that do not light each other, and asked how few sides such
a polygon can have. Castro~\cite{Castro} found a simple 24-gon. De Winter and Tokarsky~\cite{dWT} recently proved
that a hole-free lattice room with at least two sources on the tiling by isosceles right triangles has at least 24
sides~\cite[Theorem~5.1]{dWT}, and asked whether a simple polygon with fewer than 24 sides can have two mutually
invisible interior points~\cite[Section~10, item~4]{dWT}. In a lattice room every tile vertex of certain kinds is a
corner, so light that reaches one is absorbed; on the tiling by unit squares a hole-free lattice room with at least
two sources has at least 34 sides~\cite[Theorem~5.2]{dWT}. Wolecki~\cite[Theorem~1.3 and Figure~1]{Wol} gave a
22-sided example whose boundary is not a simple closed curve: a triangular hole touches the outer wall at one
point (see also~\cite[Theorem~4.5 and Remark~4.7]{dWT}). For rooms on the tiling by isosceles right triangles with
at least two sources, \cite[Section~4]{dWT} classifies the smallest rooms with posts, a partition or such a hole,
under the obstacle conditions of~\cite[Definition~4.1]{dWT}. Wolecki also reports, in his acknowledgements, an unpublished 22-sided example
of Monteil; we have found no published description of it, and we do not know whether it is a simple polygon.

\begin{theorem}\label{thm:main}
The simple polygon $R$ of Figure~\ref{fig:room}, with 22 sides, contains interior points $P=(0,0)$ and
$Q=(2,2)$ that are mutually invisible: no light path in $R$ joins $P$ to $Q$.
\end{theorem}

\emph{The idea.} Colour the squares of $R$ with five letters so that a light path, which takes the colour of the
square it is in, changes colour by a fixed rule each time it meets a grid line (Lemma~\ref{lem:colour}). Light is
absorbed at the 22 corners, but six further grid points on the walls let it through, so corners alone do not
block it. At the four of those points with an odd coordinate all the squares have one colour, and a half-turn
about such a point shows that a path keeps its class, $\{A,B\}$ or $\{D,E\}$, from one grid point with both
coordinates even to the next (Figure~\ref{fig:halfturn}). The squares at $P$ are coloured $A$ and $B$ and those
at $Q$ are coloured $D$ and $E$, so no path joins them. Remark~\ref{rem:fold} explains the colouring as the
folding of $R$ onto a tile of five squares.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=1.05]
  \definecolor{cA}{RGB}{198,219,239}\definecolor{cB}{RGB}{158,202,225}
  \definecolor{cC}{RGB}{230,230,230}
  \definecolor{cD}{RGB}{253,208,162}\definecolor{cE}{RGB}{253,174,107}
  \foreach \x/\y/\c in {0/4/A,-1/-1/A,0/-1/A,0/3/B,-1/0/B,0/0/B,1/3/C,-2/0/C,1/0/C,1/2/D,-2/1/D,1/1/D,2/2/E,-3/1/E,2/1/E}
    {\fill[c\c] (\x,\y) rectangle ++(1,1); \node[font=\small] at (\x+0.5,\y+0.5) {$\c$};}
  \draw[gray!60,very thin] (-3.4,-1.4) grid (3.4,5.4);
  \draw[very thick] (-3,1)--(-2,1)--(-2,0)--(-1,0)--(-1,-1)--(1,-1)--(1,0)--(2,0)--(2,1)--(3,1)--(3,3)--(2,3)
    --(2,4)--(1,4)--(1,5)--(0,5)--(0,3)--(1,3)--(1,1)--(-1,1)--(-1,2)--(-3,2)--cycle;
  \foreach \p in {(0,-1),(0,1),(1,2),(3,2),(0,4),(-2,2)} \draw[fill=white] \p circle (2.2pt);
  \fill (0,0) circle (2.6pt); \node[font=\small,fill=white,inner sep=1pt] at (0.24,-0.24) {$P$};
  \fill (2,2) circle (2.6pt); \node[font=\small,fill=white,inner sep=1pt] at (2.24,1.76) {$Q$};
  \foreach \x in {-3,...,3} \node[font=\scriptsize,gray] at (\x,-1.7) {$\x$};
  \foreach \y in {-1,...,5} \node[font=\scriptsize,gray] at (-3.75,\y) {$\y$};
\end{tikzpicture}
\caption{The room $R$: 15 unit squares, 22 sides. Letters give the colouring of Lemma~\ref{lem:colour}. Open
circles mark the six grid points on the walls that are not corners; light reflects there. The corners in order
are $(-3,1)$, $(-2,1)$, $(-2,0)$, $(-1,0)$, $(-1,-1)$, $(1,-1)$, $(1,0)$, $(2,0)$, $(2,1)$, $(3,1)$, $(3,3)$,
$(2,3)$, $(2,4)$, $(1,4)$, $(1,5)$, $(0,5)$, $(0,3)$, $(1,3)$, $(1,1)$, $(-1,1)$, $(-1,2)$, $(-3,2)$.}
\label{fig:room}
\end{figure}

\section{The room and its colouring}

The room $R$ is the union of the 15 closed unit squares drawn in Figure~\ref{fig:room}. Its boundary consists of
28 unit edges. Every boundary grid point meets exactly two of them, and the walk through the corners listed in the
caption traverses all 28 once, so the boundary is a single simple closed curve; merging collinear unit edges leaves
the 22 sides listed in the caption. Each of $P$ and $Q$ is a corner of
four squares of $R$, so both are interior points.

A light path in $R$ will carry a letter, the colour of the square it is in, and the colouring is chosen so that
the letter changes by a rule fixed in advance whenever the path meets a grid line, whether it crosses into the
next square or bounces off a wall. Every wall lies on a grid line. Give each grid line a type by its direction and the parity of its coordinate:
$H_0$ and $H_1$ for the horizontal lines $y=k$ with $k$ even and odd, and $V_0$, $V_1$ for the vertical lines
$x=k$ likewise. To each type assign a transposition of the five letters $A,\dots,E$:
\[
  \sigma_{H_0}=(A\,B),\qquad \sigma_{V_1}=(B\,C),\qquad \sigma_{H_1}=(C\,D),\qquad \sigma_{V_0}=(D\,E).
\]
Together the four transpositions link the letters in a chain $A,B,C,D,E$, and a ray changes letter one step
along the chain at a time. For example, a ray that leaves $P$ into the $B$ square $[0,1]^2$ and crosses the line
$x=1$, of type $V_1$, enters the square $[1,2]\times[0,1]$, which is coloured $\sigma_{V_1}(B)=C$.

\begin{lemma}\label{lem:colour}
Colour the squares as in Figure~\ref{fig:room}. Let $s$ be a square of $R$ with colour $c$, and let $e$ be a side
of $s$ lying on a line of type $t$. If $e$ is shared with another square of $R$, that square has colour
$\sigma_t(c)$. If $e$ lies on the boundary of $R$, then $\sigma_t(c)=c$.
\end{lemma}

\begin{proof}
A check of the $15\times4$ square sides; the script \texttt{verify\_room22.py} that accompanies this note
makes it by machine. For instance, the two $A$ squares below $P$ have $B$ squares above them across the
line $y=0$, of type $H_0$, and the wall below them is $y=-1$, of type $H_1$, which fixes $A$. The other sides
are checked the same way.
\end{proof}

Call a grid point of $R$ \emph{passable} if it is not a corner of $R$. A ray can pass through such a point, or
reflect at it when it lies on a wall.

\begin{lemma}\label{lem:points}
The passable points are $P$, $Q$ and the six points marked in Figure~\ref{fig:room}. The colours of the squares
containing each one are:
\begin{center}
\begin{tabular}{@{}llll@{}}
\toprule
both coordinates even & colours & a coordinate odd & colours\\
\midrule
$P=(0,0)$ & $A,A,B,B$ & $(0,-1)$ & $A,A$\\
$(0,4)$ & $A,B$ & $(0,1)$ & $B,B$\\
$Q=(2,2)$ & $D,D,E,E$ & $(1,2)$ & $D,D$\\
$(-2,2)$ & $D,E$ & $(3,2)$ & $E,E$\\
\bottomrule
\end{tabular}
\end{center}
In particular each passable point with an odd coordinate meets squares of a single colour, and each passable
point with both coordinates even meets colours from only one of the classes $\{A,B\}$ and $\{D,E\}$.
\end{lemma}

\begin{proof}
Read off the figure: the grid points of $R$ other than the 22 corners are exactly these eight. The script
\texttt{verify\_room22.py} checks the list and the table.
\end{proof}

\section{Proof of the theorem}

Suppose a light path $\gamma$ runs from $P$ to $Q$ without meeting a corner. If its first leg is horizontal or
vertical, every leg lies on the line $y=0$ or $x=0$, which does not contain $Q$. So no leg is parallel to an axis.

\emph{Colour along the path.} Away from grid lines, $\gamma$ lies in the interior of a single square, so it has
a colour there. When $\gamma$ meets a line of type $t$ at a point that is not a grid point, it either crosses
into the neighbouring square or reflects off a wall. By Lemma~\ref{lem:colour}, in both cases the colour changes
from $c$ to $\sigma_t(c)$.

\emph{Unfolding.} Reflect the room in the wall at each bounce instead of reflecting the ray. The path becomes a
straight segment from $P$ to an image $Q'$ of $Q$. Reflection in a line $x=k$ sends $x=j$ to $x=2k-j$, which
has the same parity as $j$, and similarly for horizontal lines. So the unfolding preserves the type of every
grid line, and the sequence of line types met by $\gamma$ is the sequence met by the straight segment. It also
preserves the parity of the coordinates of grid points, so $Q'$ has both coordinates even. Write
$Q'-P=2g(a,b)$ with $g\ge1$ and $\gcd(a,b)=1$; both $a$ and $b$ are nonzero.

\emph{Grid points on the segment.} The point $\lambda\,2g(a,b)$ is a grid point exactly when $2g\lambda$ is an
integer, because $\gcd(a,b)=1$. So the segment meets grid points at $v_j=j(a,b)$ for $j=0,1,\dots,2g$, in
order. Since $a$ and $b$ are not both even, $v_j$ has both coordinates even for even $j$ and an odd coordinate
for odd $j$. Undoing the unfolding sends $v_j$ to the point $w_j$ of $R$ at which $\gamma$ meets the corresponding
grid point, with the same parities; $w_0=P$ and $w_{2g}=Q$. For $0<j<2g$ the point $w_j$ is not a corner, since
$\gamma$ is not absorbed before it reaches $Q$, so it is a passable point; if it lies on a wall, $\gamma$ reflects
there in the one straight wall through it. Just before and just after $w_j$, the colour of $\gamma$ is the colour
of a square of $R$ at $w_j$; the two may differ.

\emph{The step from $v_{2i}$ to $v_{2i+2}$} (Figure~\ref{fig:halfturn}). Let $o=v_{2i+1}$. The half-turn about $o$ swaps the two halves of
the segment between $v_{2i}$ and $v_{2i+2}$, and, since $o$ is a grid point, it preserves the type of every grid
line. Hence walking from $o$ back to $v_{2i}$ meets the same sequence of line types $t_1,t_2,\dots,t_r$ as
walking from $o$ forward to $v_{2i+2}$, and $\gamma$ meets the corresponding lines between $w_{2i}$ and
$w_{2i+2}$. By Lemma~\ref{lem:points}, the squares of $R$ at $w_{2i+1}$ all have the same colour $c$, so $\gamma$
has colour $c$ just before and just after it passes $w_{2i+1}$. Each $\sigma_t$ is its own inverse,
so the colour of $\gamma$ just after it leaves $w_{2i}$ and the colour just before it reaches $w_{2i+2}$ are both
$\sigma_{t_r}\cdots\sigma_{t_1}(c)$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=0.85]
  \draw[gray!50,very thin] (-0.4,-0.4) grid (4.4,6.4);
  \foreach \x in {0,...,4} \node[font=\scriptsize,gray] at (\x,-0.7) {$\x$};
  \foreach \y in {0,...,6} \node[font=\scriptsize,gray] at (-0.7,\y) {$\y$};
  \draw[thick] (0,0)--(4,6);
  \foreach \p in {(2/3,1),(1,1.5),(4/3,2),(8/3,4),(3,4.5),(10/3,5)} \fill \p circle (1.3pt);
  \node[font=\scriptsize,anchor=north west,inner sep=1.5pt] at (2/3,1) {$H_1$};
  \node[font=\scriptsize,anchor=north west,inner sep=1.5pt] at (1,1.5) {$V_1$};
  \node[font=\scriptsize,anchor=north west,inner sep=1.5pt] at (4/3,2) {$H_0$};
  \node[font=\scriptsize,anchor=south east,inner sep=1.5pt] at (8/3,4) {$H_0$};
  \node[font=\scriptsize,anchor=south east,inner sep=1.5pt] at (3,4.5) {$V_1$};
  \node[font=\scriptsize,anchor=south east,inner sep=1.5pt] at (10/3,5) {$H_1$};
  \draw[fill=white] (0,0) circle (2.4pt) node[below right,font=\small] {$v_{2i}$};
  \fill (2,3) circle (2.6pt) node[right,font=\small,fill=white,inner sep=1pt,xshift=2pt] {$o=v_{2i+1}$};
  \draw[fill=white] (4,6) circle (2.4pt) node[right,font=\small] {$\,v_{2i+2}$};
\end{tikzpicture}
\caption{The step from $v_{2i}$ to $v_{2i+2}$ in the unfolded plane, drawn for the direction $(a,b)=(2,3)$ with
$v_{2i}$ at the origin. Walking out from the odd point $o$ either way, the segment meets lines of types $H_0$,
$V_1$, $H_1$ in that order, because the half-turn about $o$ maps the grid to itself and keeps the type of every
line. So the colour changes the same way on both halves, starting from the single colour at $o$.}
\label{fig:halfturn}
\end{figure}

\emph{Conclusion.} The colour just after $w_{2i}$ is the colour of a square of $R$ at $w_{2i}$, and the colour
just before $w_{2i+2}$ is the colour of a square at $w_{2i+2}$. By Lemma~\ref{lem:points}, the class $\{A,B\}$ or
$\{D,E\}$ of the point $w_{2i}$ therefore equals that of $w_{2i+2}$. By induction $P=w_0$ and $Q=w_{2g}$ lie in
the same class. But the squares at $P$ are coloured $A$ and $B$, and those at $Q$ are coloured $D$ and $E$. This
contradiction proves the theorem. \qed

\section{Remarks}

\begin{remark}\label{rem:fold}
Let $S$ be the union of the five unit squares with lower left corners $(0,-1)$, $(0,0)$, $(1,0)$, $(1,1)$ and
$(2,1)$. Then $R$ is the union of $S$ and its mirror images in the lines $x=0$ and $y=2$, and the letter of a
square of $R$ is the letter, $A$ to $E$ in this order, of the square of $S$ onto which it folds. So
Lemma~\ref{lem:colour} says that folding $R$ onto $S$ is consistent, as in Tokarsky's construction of rooms from
reflected copies of one tile~\cite{Tok}; see~\cite[Section~8]{dWT}, which also uses a theorem of Tokarsky and
Boese~\cite{TB} as stated there. The points $P$ and $(0,4)$ fold to $(0,0)$, and $Q$ and $(-2,2)$ to $(2,2)$; these
lie inside sides of $S$, not at its vertices. In Tokarsky's rooms the points to be made invisible fold to a vertex
of the tile, and light is stopped by making vertices of the copies corners of the room; Tokarsky's main lemma and
Wolecki's extension of it~\cite[Lemma~3.1]{Wol} say that no light path in a suitable triangle leaves a vertex and
returns to it. Here the four passable points with an odd coordinate fold to corners of $S$ with angle $90^\circ$, at
which a folded light path turns back on itself; the half-turn step of the proof records this. In the unfolded plane
$v_{2i+1}=(v_{2i}+v_{2i+2})/2$, and $w_{2i+1}$ lies halfway along $\gamma$ between $w_{2i}$ and $w_{2i+2}$. Midpoints
of this kind form the blocking sets of Leli\`evre, Monteil and Weiss~\cite[Lemmas~12(b) and~14(c),
Proposition~15]{LMW}, whose points stop light; here light passes through them, and the argument follows where it
goes next.
\end{remark}

\begin{remark}
$R$ is not a lattice room in the sense of~\cite[Definition~2.1]{dWT}: the wall points $(0,-1)$, $(0,1)$, $(1,2)$
and $(3,2)$ have an odd coordinate and are not corners, so the bound of 34 sides does not apply. The blocking
lemma~\cite[Lemma~2.2]{dWT} cannot apply for any lattice $\Lambda$ with $P\in2\Lambda$, since it would make $P$
invisible from itself, whereas the ray from $P$ along the line $x=0$ reflects at $(0,1)$ and returns to $P$. Nor is $R$ one of
the rooms of~\cite[Theorem~7.2]{dWT}, which lie on the tiling by triangles with angles $30^\circ$, $60^\circ$ and
$90^\circ$ and have at least 27 sides.
Nor does~\cite[Theorem~7.4]{dWT} apply, where a symmetry of the room takes the place of a missing corner: the only
nontrivial symmetry of $R$ is the reflection in the line $x+y=2$, which exchanges $P$ and $Q$ and fixes none of the
four points above. The argument also shows that $(-2,2)$ is invisible from $P$ and that $(0,4)$ is invisible from
$Q$.
\end{remark}

\begin{remark}
Whether a simple polygon with fewer than 22 sides can have two mutually invisible interior points remains open.
\end{remark}

\begin{remark}
An exact ray trace in $R$, from $P$ in each of the 368 primitive integer directions $(a,b)$ with
$|a|,|b|\le 12$ and up to 3000 reflections, never reaches $Q$, while the same program finds rays from $P$ to
$(0,4)$. Such a search proves nothing on its own; it is a check on the statement. It is part of
\texttt{verify\_room22.py}.
\end{remark}

\subsection*{Code and data} {\raggedright The program \texttt{verify\_room22.py}, its mutation tests and the
source of this note are archived at Zenodo,
\href{https://doi.org/10.5281/zenodo.25191809}{doi:10.5281/zenodo.25191809}, and are in the folder
\texttt{simple-22gon-invisible-points} of \url{https://github.com/jvvk/mathematics} at the tag
\texttt{simple-22gon-invisible-points-v1}.\par}

\subsection*{AI use} Prepared with AI assistance.


\begin{thebibliography}{9}
\bibitem{Castro} D.~Castro, Corrections, \emph{Quantum} 7(3) (January/February 1997) 42.
\bibitem{dWT} J.~C.~F. de Winter and G.~W. Tokarsky, Unilluminable rooms: minimal examples, classifications and
  exceptions, arXiv:2611.13226v1 (2026).
\bibitem{LMW} S.~Leli\`evre, T.~Monteil and B.~Weiss, Everything is illuminated, \emph{Geom. Topol.} 20(3) (2016)
  1737--1762, doi:10.2140/gt.2016.20.1737.
\bibitem{Klee} V.~Klee, Is every polygonal region illuminable from some point?, \emph{Amer. Math. Monthly}
  76(2) (1969) 180.
\bibitem{PP} L.~S. Penrose and R.~Penrose, Puzzles for Christmas, \emph{New Scientist} 4 (1958) 1580--1581,
  1597--1598.
\bibitem{TB} G.~W. Tokarsky and F.~G. Boese, Invisible points in a house of mirrors, \emph{Math. Mag.} 73(5)
  (2000) 364--369.
\bibitem{Tok} G.~W. Tokarsky, Polygonal rooms not illuminable from every point, \emph{Amer. Math. Monthly}
  102(10) (1995) 867--879.
\bibitem{Wol} A.~Wolecki, Illumination in rational billiards, arXiv:1905.09358v3 (2024).
\end{thebibliography}
\end{document}